\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{amsmath,amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=227mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{28,65,94}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Wh}{\operatorname{Wh}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\absdeg}{\mathcal D}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title[Smooth $s$-cobordisms of the quaternionic three-manifold]%
{Smooth $s$-cobordisms of the quaternionic three-manifold}
\author[Renxun Huang]{\NoCaseChange{Contributed by Renxun Huang}}
\date{}
\hypersetup{pdftitle={Smooth s-cobordisms of the quaternionic three-manifold},
 pdfauthor={Renxun Huang},pdfcreator={},pdfproducer={},
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\begin{document}
\begin{abstract}
We construct a smooth self-$s$-cobordism of $S^3/Q_8$ whose iterates,
including the product, are pairwise nondiffeomorphic even after
interior connected sums with arbitrary smooth homotopy four-spheres.
Capping the marked iterates gives embedded projective planes with
Miyazawa degrees $3^n$. A finite-order argument removes the boundary
markings.
\end{abstract}
\maketitle

\section{Introduction}

Let $Q_8=\{\pm1,\pm i,\pm j,\pm k\}$ act freely on the unit
quaternions by multiplication, and put $M=S^3/Q_8$ and $I=[0,1]$.
Problem~4.56 of the Kirby list \cite{K3} asks whether a smooth
four-dimensional $s$-cobordism between closed three-manifolds must
be a product. We give a negative answer with both ends equal to $M$.

An $s$-cobordism here is a compact smooth cobordism in which the
inclusions of both ends are simple homotopy equivalences.
A marking of a self-cobordism specifies identifications of its two
ends with $M$. Write $W^n$ for the result of stacking $n$ copies
using these identifications and put $W^0=M\times I$. A connected
sum with a closed four-manifold will always be taken in the interior.

\begin{theorem}\label{main}
There exists a marked smooth oriented $s$-cobordism $W$ from $M$
to itself with the following property. For all distinct nonnegative
integers $n,m$ and all smooth homotopy four-spheres $\Theta,\Theta'$,
\[
                 W^n\#\Theta\ \not\cong\ W^m\#\Theta'
\]
as smooth manifolds. No condition on the boundary values, the order
of the ends, or the orientation of a diffeomorphism is imposed.
\end{theorem}

\subsection*{The role of homotopy spheres}
There is a simple reason to allow the two homotopy spheres in
Theorem~\ref{main} to vary independently. Removing two ball interiors
from an exotic four-sphere would already give a nonproduct
$s$-cobordism of $S^3$, as explained by Verjovsky
\cite[Corollary~14 and Remark~15]{V} in connection with the
constructions in \cite{OAI}. Even for $M$, inserting a homotopy
sphere $\Theta$ into the cylinder gives an immediate obstruction
whenever $\#^8\Theta$ is exotic. To see this, lift the summing ball to
$S^3\times I$. There are eight lifts, and the punctured homotopy
sphere is simply connected. Thus capping the universal cover
of the resulting cobordism with two balls gives $\#^8\Theta$, whereas a product
cover caps off to $S^4$ by extension of diffeomorphisms of $S^3$
\cite[Theorem~3.1]{Mc}. The spheres in \cite[Theorem~1.1(2)]{OAI} are claimed to
satisfy this hypothesis. Our argument is independent of that claim.
Taking $m=0$ rules out obtaining any positive iterate of $W$ by
inserting a homotopy sphere into the cylinder.

The quaternionic manifold already occurs in the work of Cappell
and Shaneson on $s$-cobordisms. In their corrigendum~\cite{CS}
they withdrew the smoothability claim for their topological
counterexamples. See also \cite[Problem~4.56, Remark~(1)]{K3}.
Akbulut \cite{A} proved that the universal cover of a particular
Cappell--Shaneson cobordism is a smooth product. We do not identify
our cobordism with theirs or determine the smooth type of its cover.

\subsection*{A surgery criterion}
Consider a smooth two-knot $L\subset S^4$, that is, a smoothly
embedded two-sphere. Write $X(L)$ for the oriented four-manifold
obtained by surgery on $L$, and $\absdeg(L)$ for Miyazawa's
absolute degree for the spin structure \cite[Definition~3.4]{Mi}.
A theorem of Miyazawa, Park and Taniguchi \cite[Theorem~1.8]{MPT}
lets us compare two choices of meridian. For two-knots $L,L'$
in $S^4$, an orientation-preserving diffeomorphism $X(L)\to X(L')$
implies equality of their degrees even if it does not respect
the cores of the surgery pieces.

\begin{theorem}[Surgery criterion]\label{criterion}
Suppose that $\absdeg(L)\ne 1$ and that $G=\pi_1 X(L)$ contains
an element $m$ with
\[
             G/\ncl{m^4}\cong C_4 ,
\]
where $C_4$ is cyclic of order four and the double brackets denote
normal closure. Then there is a smooth $s$-cobordism from $M$ to
itself which is not diffeomorphic to $M\times I$.
\end{theorem}

The two hypotheses serve different purposes. A normal circle of
the standard projective plane $P_+\subset S^4$ of normal Euler
number $+2$ has order four in the boundary of its disk bundle.
When we knot a disk of the zero section, this circle is identified
with a meridian of the new knot. The group hypothesis ensures
that the replacement preserves the fundamental group of the
region between two normal circle bundles. The degree hypothesis
detects the replacement after we fill the two boundary components
back in.

There is a difficulty with applying the degree theorem directly.
Surgery on a circle representing $m$ produces a belt sphere $J$
in a homotopy four-sphere $\Sigma$. Even if $X(L)$ was obtained
from the standard sphere, the new $\Sigma$ need not be known to
be standard. In Section~\ref{one} we first deduce an oriented
identification $\Sigma\cong S^4$ from the product assumption.
Only then do we compare the two knots in $S^4$.

For our example we take the two-twist spin of the pretzel knot
$P(-2,3,7)$. Its degree is three. The surgery manifold is a mapping torus, but the section
through a fixed point of the monodromy fails the group hypothesis.
Section~\ref{circle} constructs a different circle by changing
a lift of a reflection of the $(2,3,7)$ orbifold.
Sections~\ref{annulus} and~\ref{one} prove
Theorem~\ref{criterion} and apply it to this example.

\subsection*{From one copy to all powers}
Comparing two positive powers gives no reason for either capped
manifold to be standard. We therefore use the degree on pairs
in homotopy spheres. The two connected sums in the proof occur
at different points. At a surface point the inverse image of a
summing ball in the branched cover is a single ball with fixed
disk. Away from the surface there are two balls interchanged by
the involution. In Section~\ref{degree} we show that the first
operation multiplies the degree by three for our example, while
the second contributes a factor of absolute value one.
Section~\ref{powers} uses the finite mapping class group of $M$
to turn this computation for marked cobordisms into
Theorem~\ref{main}. Corollary~\ref{odd} gives the same construction
with any odd degree greater than one.

\subsection*{AI disclosure}
The original construction and proof were obtained using Astra.
ChatGPT was used to extend the argument and prepare this manuscript.
The author claims no credit for the results. The author decided to
make this document public because it may be of interest to the
mathematical community. Anyone who works through the details and
writes an exposition should receive full credit.

\section{Changing the surgery circle}\label{circle}

For a smooth embedded two-sphere $K$ in an oriented homotopy
four-sphere $B$, let $X_B(K)$ denote the closed manifold obtained
by replacing $S^2\times D^2$ with $D^3\times S^1$. Use a normal
trivialization and the product boundary identification. The
oriented normal bundle is trivial and the homotopy class of its
oriented trivialization is unique, since the Euler number is
$[K]^2=0$ and $[S^2,\mathrm{SO}(2)]=0$. We omit $B$ from the notation
when it is the standard $S^4$. Write $C_j$ for a cyclic group of
order $j$ and $\ncl{u}$ for normal closure.

\subsection{The two surgeries}
Write $E_K=B\setminus\Int\nu K$ for the exterior. Alexander
duality gives $H_*(E_K;\Z)\cong H_*(S^1;\Z)$, generated in
degree one by a meridian. The inclusion of the common boundary
into $D^3\times S^1$ induces an isomorphism on fundamental groups.
Van Kampen and Mayer--Vietoris therefore give
\[
 \pi_1 E_K\xrightarrow{\;\cong\;}\pi_1 X_B(K),\qquad
 H_*(X_B(K);\Z)\cong H_*(S^1\times S^3;\Z).
\]
In the second computation the map on $H_1$ from the boundary to
the two pieces is, up to signs, the diagonal $\Z\to\Z^2$.
This leaves a single generator in degree one and zero in degree
two. The remaining groups follow by duality.

The core $\{0\}\times S^1$ of the attached piece represents the
original meridian. Reversing the surgery on a different circle
allows us to retain the same closed manifold with a new choice of
meridian. The next lemma records the three consequences we will
need of the relation on its fourth power.

\begin{lemma}\label{surgery}
Let $X$ be a closed oriented smooth manifold with the integral
homology of $S^1\times S^3$, and put $G=\pi_1 X$. Suppose $m\in G$
satisfies
\begin{equation}\label{four}
                       G/\ncl{m^4}\cong C_4 .
\end{equation}
Surgery on an embedded representative of $m$, with either framing,
gives a homotopy four-sphere $\Sigma$ with a belt sphere $J$.
The exterior group of $J$ is $G$ with meridian $m$, the double
cover of $\Sigma$ branched over $J$ is a homotopy four-sphere,
and $X_\Sigma(J)$ is orientation-preservingly diffeomorphic to $X$.
\end{lemma}
\begin{proof}
Choose a generator of $H_1(X;\Z)$ and let $q$ be the coordinate
of $[m]$. The abelianization of the group on the left of
\eqref{four} is $\Z/(4q)$, so $q=\pm1$. As the quotient itself is
cyclic, the image of $m$ generates it. Taking successive quotients
now gives
\begin{equation}\label{tower}
 G/\ncl{m^4}\cong C_4\ \longrightarrow\
 G/\ncl{m^2}\cong C_2\ \longrightarrow\
 G/\ncl{m}=1 .
\end{equation}
The last group controls the ambient manifold and the middle group
controls the double branched cover. We will use the full order-four
quotient in Section~\ref{annulus}.

By general position a representative circle $\gamma$ can be chosen
embedded. Its oriented normal bundle is trivial. For either framing set
\[
 \Sigma=(X\setminus\Int\nu\gamma)\cup_{S^1\times S^2}
                   (D^2\times S^2),\qquad J=\{0\}\times S^2 .
\]
General position also allows loops and homotopies of loops to
avoid $\gamma$. Thus the common exterior
$X\setminus\Int\nu\gamma=\Sigma\setminus\Int\nu J$ has group $G$.
Under the chosen framing the circle $\partial D^2\times\{z\}$
on its boundary is a push-off of $\gamma$, so represents $m$.
Surgery on $J$ removes precisely the piece we just inserted.
It restores the original framed neighborhood of $\gamma$ by the
inverse boundary identification. This gives the oriented
diffeomorphism $X_\Sigma(J)\cong X$ for either starting framing.

By van Kampen, $\pi_1\Sigma=G/\ncl{m}=1$. Replacing
$S^1\times D^3$ by $D^2\times S^2$ raises the Euler characteristic
from zero to two. Poincar\'e duality and the universal coefficient
theorem show that $H_2(\Sigma;\Z)$ is free, hence zero. Thus
$\Sigma$ is a simply connected homology sphere. Collapsing the
complement of an oriented coordinate ball gives a degree-one
map to $S^4$, which is a homotopy equivalence by Whitehead's theorem.

For the double cover let $K_2=\ker(G\to C_2)$, with the map in
\eqref{tower}. The connected double cover of the exterior has
group $K_2$. Its boundary is the connected double cover of
$S^1\times S^2$ in the first factor. Filling along the lifted
meridian kills the lift of $m^2$, as is seen from the local
branching map $(z,u)\mapsto(z^2,u)$ on $D^2\times S^2$.
The normal closures of $m^2$ in $K_2$ and in $G$ coincide.
Indeed each element of $G$ is $k$ or $km$ with $k\in K_2$, and
these two elements give the same conjugate of $m^2$. The group
of the branched cover is therefore
\[
 K_2/\ncl{m^2}_{K_2}
       \cong \ker\bigl(G/\ncl{m^2}\longrightarrow C_2\bigr)=1 .
\]
Its Euler characteristic is $2\chi(\Sigma)-\chi(J)=2$, so the
same homology and degree-one argument applies.
\end{proof}

\subsection{A mapping torus}

Let $K=P(-2,3,7)$ be the pretzel knot, $Y$ its double branched
cover, and $\phi$ the covering involution. Take the two-twist spin
$T=\tau_{2,0}K$ in $S^4$. We will use the oriented identification
\begin{equation}\label{mt}
 X=X(T)\cong (Y\times[0,1])/\bigl((z,1)\sim(\phi(z),0)\bigr).
\end{equation}
Indeed twist spinning gives the fibration with punctured fiber
$Y$ \cite{Zeem}. Sphere surgery caps the fiber, giving the deck
monodromy on the closed fiber. See also the description of the
double cover with its deck action immediately before
\cite[Example~5.5]{Ku}. We use the orientation induced by surgery.
Reversing the circle coordinate reverses the orientation of this
mapping torus since $\phi^2=\id$.

Here $Y$ is a Brieskorn integral homology sphere of type $(2,3,7)$.
The involution for the Montesinos presentation covers the reflection
of the base orbifold fixing the three cone points
\cite[Sections~4.1--4.2]{KuT}, \cite[Example~5.5]{Ku}.
In particular it preserves the regular-fiber subgroup. Write
$\Pi=\pi_1Y$. The Seifert projection gives
\begin{equation}\label{central}
 1\longrightarrow Z\longrightarrow\Pi\longrightarrow\Delta
 \longrightarrow 1,\qquad
 \Delta=\langle x,y\mid x^2=y^3=(xy)^7=1\rangle ,
\end{equation}
where $Z$ is the central infinite cyclic fiber group.
To see the injectivity of the fiber group,
pull back the orbifold circle bundle to the hyperbolic plane.
The pullback is a trivial circle bundle and its total space
covers $Y$. The fiber is central in $\Pi$ since the base and
the circle fibration are oriented. Both $\Pi$
and $\Delta$ are perfect, the first by the homology of $Y$ and
the second by surjectivity. The Wang sequence gives
$H_*(X;\Z)\cong H_*(S^1\times S^3;\Z)$.

\subsection{Choosing the stable letter}
The projection $\ell$ of the mapping torus and the Seifert
projection of its fiber give
\[
 1\longrightarrow\Pi\longrightarrow G
     \xrightarrow{\;\ell\;}\Z\longrightarrow 1,\qquad
 \Pi/Z=\Delta .
\]
The subgroup $Z$ is normal in $G$ since the monodromy preserves
the fibration. In fact the involution reverses the orientation of
the fibers, so $Z$ need only be central in $\Pi$. Each choice
$t\in\ell^{-1}(1)$ splits the first sequence. Changing $t$ by
left multiplication by $a\in\Pi$ changes its induced action on
$\Delta$ by left composition with conjugation by the image of $a$.

\begin{proposition}\label{meridian}
The group $G=\pi_1X$ of \eqref{mt} has an element $m$ satisfying \eqref{four}.
\end{proposition}
\begin{proof}
Realize the base as the double of a hyperbolic triangle with
side reflections $A,B,C$ and choose $x=AB$, $y=BC$, $xy=AC$.
The angles at the intersections of the pairs $(A,B)$, $(B,C)$
and $(A,C)$ are respectively $\pi/2,\pi/3,\pi/7$.
The orientation-preserving subgroup of the reflection group is
$\Delta$. The fixed circle of the base reflection passes through all
three cone points. Cutting along it gives the two copies of
the triangle, so we may use $C$ as a lift of that reflection.
Any other lift differs by an element of the deck group $\Delta$.
The choice of a path to the basepoint in the monodromy
description has the same inner-automorphism ambiguity.
Thus the action of an initial positive stable letter $t_0$ on
$\Delta$ is conjugation by $\delta C$ for some $\delta\in\Delta$.
Multiplying $t_0$ on the left by a lift of
$\delta^{-1}$ in $\Pi$ gives a stable letter $t$ inducing $\Ad C$.
No relation on $t^2$ in $G$ is needed.

Choose $a\in\Pi$ above $x$ and set $m=at$. Its action downstairs is
conjugation by $xC$. Since $x^2=1$, the reflections $A,B$ commute,
so $y^{-1}xy=CB(AB)BC=C(AB)C=CxC$. Thus
\[
                  (xC)^4=v^2,\qquad v=xy^{-1}xy .
\]
Here $(xC)^4$ is an element of the triangle group. This
calculation determines the action of $m^4$ on $\Delta$, even
though $\ell(m^4)=4$ and $m^4$ does not belong to $\Pi$.

We claim $v^2$ normally generates $\Delta$. In the quotient killing
$v^2$, put $x_i=y^ixy^{-i}$ for $i\in\Z/3$. Since $v=x_0x_2$,
the involutions $x_0,x_2$ commute. Conjugating by $y$ makes all
three commute. They generate a normal elementary abelian $2$-subgroup,
because $y$ permutes them and $x=x_0$. The remaining cyclic quotient
has $y^3=y^7=1$ and is trivial. Thus the entire quotient is abelian
and hence trivial by perfectness.

In $G/\ncl{m^4}$ let $H$ and $Z'$ be the images of $\Pi$ and $Z$.
Let $\rho:\Delta\to H/Z'$ be the induced surjection.
For $u\in\Delta$, choose a lift $\widehat u\in\Pi$.
The elements $m^4\widehat u m^{-4}$ and $\widehat u$ agree in
$H$. Projecting further gives
\[
               \rho(v^2)\rho(u)\rho(v^2)^{-1}=\rho(u).
\]
At this stage we know that $\rho(v^2)$ is central. A central
normal generator generates a cyclic group. Perfectness gives
$H/Z'=1$, and $H=Z'$ is itself a cyclic quotient of the perfect
group $\Pi$. Thus $H=1$. Only the image of $m$ remains, of order
dividing four. Projection to the mapping-torus circle followed by
reduction modulo four gives the reverse surjection onto $C_4$.
\end{proof}

To see why changing the circle matters, take the section through
a fixed point of $\phi$ and let $t_*$ be its class. With this
basepoint $G=\Pi\rtimes_{\phi_*}\Z$ and $\phi_*^2=\id$.
Thus $t_*^4$ is central and imposing $t_*^4=1$ gives precisely
$\Pi\rtimes_{\phi_*}C_4$, which is infinite. Both $m$ and $t_*$
map to $1$ under $\ell$, but only $m$ satisfies \eqref{four}.

\section{Local knotting of a tubular annulus}\label{annulus}

Throughout this section let $X,m$ be any data satisfying
Lemma~\ref{surgery}, and let $(\Sigma,J)$ be the resulting pair.
In particular $\pi_1(\Sigma\setminus J)=G$ and the meridian is $m$.
We specify the markings in the construction because a diffeomorphism
of the abstract ends alone gives no prescription for attaching the
two caps.

\subsection{The order of the normal circle}
Let $P_+\subset S^4$ be the standard
projective plane of normal Euler number $+2$. Choose concentric
closed normal disk bundles $N_i\subset\Int N_o$ about $P_+$.
Their difference
\[
                 W_0=N_o\setminus\Int N_i\cong M\times I
\]
is marked by radial projection, with the outer boundary incoming.
This fixes our orientation convention for $M$.

Write $\mathrm{Pin}(2)=S^1\cup jS^1$ inside the unit quaternions.
The inclusions $Q_8\subset\mathrm{Pin}(2)\subset S^3$ give a
circle bundle
\[
             S^3/Q_8\longrightarrow S^3/\mathrm{Pin}(2)=\RP^2 .
\]
The nonidentity component acts by inversion on the circle.
The pullback along $S^2\to\RP^2$ is the Hopf bundle with its
fibers divided by $S^1\cap Q_8=\langle i\rangle$. This raises
its transition functions to the fourth power, giving Euler number
$\pm4$. Evaluation on the orientation cover doubles the twisted
Euler number downstairs. Thus the absolute value downstairs is two.
Over $\RP^2$ a real two-plane bundle with this orientation
character is determined by its twisted Euler class, up to the
choice of sign of the local orientation system. This follows by
extending an identification over the one-skeleton across the
single two-cell, where the difference of Euler classes is the
obstruction. With the orientation chosen above we obtain the
normal circle bundle of $P_+$.

In group terms, with a normal fiber $f$ and a lift $s$ of
the base generator, the presentation is
\[
      \langle f,s\mid sfs^{-1}=f^{-1},\ s^2=f^2\rangle .
\]
Conjugating the second relation gives $f^4=1$. There are at most
eight normal forms, and $f\mapsto i$, $s\mapsto j$ maps onto $Q_8$.
In particular a normal fiber has order four.

\subsection{The replacement and its marking}

Let $B_0\subset\Int N_o$ be a coordinate ball meeting the zero
section in a flat disk $D$. We choose $N_i$ small enough that
$B_0$ crosses its boundary. In coordinates, up to rounding
corners, the local picture is
\[
  B_0=D^2\times D^2,\quad D=D^2\times\{0\},\quad
  B_0\cap N_i=D^2\times D^2_\epsilon,\qquad 0<\epsilon<1.
\]
The portion of $W_0$ in $B_0$ has two faces. One meets the
unchanged part of $W_0$ along the boundary of the ball. The
other lies in the outgoing boundary of $W_0$.

Form the connected sum of pairs in this
chart with $(\Sigma,J)$ at a point of $J$. In oriented product charts the summing
map reflects the tangent disk and fixes the normal coordinates.
Denote the result by
\[
             (E,P)=(N_o\#\Sigma,P_+\#J).
\]
Choose a normal disk bundle $N'$ about $P$ agreeing with $N_i$
over the unchanged M\"obius band of the original core. Set
\begin{equation}\label{Wdef}
                      W=E\setminus\Int N'.
\end{equation}
The outer boundary has its old marking. On the inside we use a
bundle isomorphism of pairs
\begin{equation}\label{beta}
                   \beta:(N',P)\longrightarrow(N_i,P_+)
\end{equation}
which is the identity over the common M\"obius band
$P_+\setminus\Int D$. To construct it, identify the disk replacing
$D$ with $D$ by extending the boundary identification over the disk.
For the normal directions choose a global oriented framing of
$\nu J$, which exists since $J^2=0$. Use its restriction in the
summing chart at $J$. Its restriction to the complementary disk
then agrees along the seam with the original normal framing of $D$.
In terms of clutching functions, the relative loop in
$\mathrm{SO}(2)$ has winding number zero. Thus the bundle map
extends over the disk, unchanged on a collar of the seam. This
also verifies that the normal Euler number of $P$ is still $+2$.

Write $j^0_0,j^0_1$ for the two markings of $W_0$, regarded as
maps from $M$ into the respective boundary components. The
markings of $W$ are
\[
                 j_0=j^0_0,\qquad j_1=\beta^{-1}j^0_1 .
\]
The relative condition in \eqref{beta} will allow us to compare
the inclusions on a common set of loops.

\subsection{The two boundary inclusions}
\begin{proposition}\label{simple}
Both boundary inclusions into $W$ are simple homotopy equivalences.
In the specified markings the two maps $H_1(M;\Z)\to H_1(W;\Z)$
are equal.
\end{proposition}
\begin{proof}
\emph{The decomposition.}
Put $U=W_0\setminus\Int B_0$. Let $V_0$ be the exterior of $D$
in $B_0$, and let $V_J$ be the exterior of the complementary disk
of $J$ in the punctured $\Sigma$. Set
$A=\partial B_0\setminus\Int\nu(\partial D)$, the exterior of
the boundary unknot. We have
\[
           W_0=U\cup_A V_0,\qquad W=U\cup_A V_J .
\]
In the coordinates above, $V_0=D^2\times[\epsilon,1]\times S^1$,
where $S^1$ is the angular coordinate in the normal disk. The
face $A$ is the product of this $S^1$ with
\[
   \bigl(\partial D^2\times[\epsilon,1]\bigr)
          \cup\bigl(D^2\times\{1\}\bigr),
\]
a disk. The remaining face $D^2\times\{\epsilon\}\times S^1$
belongs to $\partial N_i$. In particular the inclusion
$A\hookrightarrow V_0$ induces an isomorphism of fundamental
groups, with generator the normal meridian.
Consequently $\pi_1U\to\pi_1W_0$ is an isomorphism. Gluing a flat
disk exterior back onto $V_J$ also preserves its group, so
$\pi_1V_J=G$. The meridian in $A$ maps to $m$ there and to $f$
in $\pi_1 U$, after fixing paths and directions.

\emph{The incoming end.}
The gluing homomorphism to $Q_8$ has kernel $4\Z$. We use
van Kampen in its pushout form to obtain
\[
       \pi_1 W=(Q_8*G)/\ncl{fm^{-1}} .
\]
Since $f^4=1$, the map from $G$ factors through $G/\ncl{m^4}$.
This quotient is generated by $m$, so the entire pushout is
generated by the image of $Q_8$. To see injectivity as well,
map the $Q_8$ factor identically to itself and use
\[
 G\longrightarrow G/\ncl{m^4}\xrightarrow{\;\cong\;}
               \langle f\rangle\subset Q_8,\qquad \bar m\longmapsto f
\]
on the other factor. The two maps agree on the common meridian
and hence give a left inverse.
Thus $\pi_1U\to\pi_1W$ is an isomorphism. The incoming boundary
lies in $U$, and its inclusion induces the original isomorphism.

\emph{The outgoing end.}
Let $C$ be the circle bundle over the common
M\"obius band. In either inner boundary its complement is filled
by a solid torus whose fundamental group is generated by a normal
fiber on the seam. Thus $\pi_1 C$ surjects onto the group of either
inner boundary. Write $i_U^0:U\to W_0$ and $i_U:U\to W$ for
the inclusions. The isomorphism
\[
 \lambda=(i_U)_*\bigl((i_U^0)_*\bigr)^{-1}:
           \pi_1W_0\longrightarrow\pi_1W
\]
compares the two constructions. Each loop in $M$ can be
represented under $j^0_1$ by a loop in $C$, and $\beta^{-1}$
fixes that loop. Using a basepoint there and paths in $U$ for
the other end gives
\[
              (j_a)_*=\lambda (j^0_a)_*,\qquad a=0,1,
\]
up to the usual conjugations for paths. Thus both inclusions
induce isomorphisms. On abelianization the path choices disappear
and the two maps agree, since the original markings were radial.

\emph{The universal cover.}
We have $\chi(E)=\chi(N')=1$, hence $\chi(W)=0$. The universal
cover $\widetilde W$ has degree eight and Euler characteristic
zero. Surjectivity on $\pi_1$ makes the lift of each end connected,
and injectivity makes that lift a universal cover, hence $S^3$.
As $H_4(\widetilde W)=0$ and
$H_3(\widetilde W,\partial\widetilde W)\cong H^1(\widetilde W)=0$,
the sequence of the pair gives
\[
 0\longrightarrow \Z \xrightarrow{\;1\mapsto(1,1)\;} \Z^2
   \longrightarrow H_3(\widetilde W;\Z)\longrightarrow 0 .
\]
The first arrow takes the relative fundamental class to the sum
of the two boundary classes, both with boundary orientation. Each
sphere by itself therefore generates $H_3(\widetilde W;\Z)\cong\Z$.
As both boundary components have trivial first and second homology,
\[
 H_2(\widetilde W;\Z)\cong H_2(\widetilde W,\partial\widetilde W;\Z)
                    \cong H^2(\widetilde W;\Z)
\]
is free, and the Euler characteristic forces its rank to be zero.
Each lifted inclusion is a homology equivalence between simply
connected CW complexes. The homological Whitehead theorem upstairs
and the group isomorphisms downstairs prove that both inclusions
are homotopy equivalences. Finally $\Wh(Q_8)=0$
\cite{Keating}, \cite[Theorem~4.5]{JM}, so they are simple.
\end{proof}

\subsection{Capping a marked cobordism}

For a marked cobordism $V$ attach $S^4\setminus\Int N_o$ to its
incoming end and $N_i$ to its outgoing end. Retain the zero section
in $N_i$ and denote the resulting closed pair by $\mathcal C(V)$.
In particular
\begin{equation}\label{caps}
       \mathcal C(W_0)=(S^4,P_+),\qquad
       \mathcal C(W)=(S^4,P_+)\#(\Sigma,J).
\end{equation}
For the second identification, the inner filling map is
$\beta^{-1}$, so filling that end recovers $(E,P)$ with its
specified zero section. The exterior filling then restores all of
$S^4$ outside $N_o$, leaving the connected sum in $B_0$ unchanged.
All pair sums use parametrized disk charts.

A diffeomorphism respecting the markings up to isotopy yields an
oriented diffeomorphism of capped pairs. Straighten the map on
boundary collars, then run each boundary isotopy across a shorter
collar, constant near both ends of the collar parameter. The
resulting map is the identity in the markings near both ends and
extends by the identity on the two abstract caps.

We shall need the following special feature of $M$. By McCullough
\cite[Table~2, Theorem~3.1 and its proof]{Mc}, the action on
first homology gives an isomorphism
\begin{equation}\label{mc}
 \pi_0\Diff(M)\longrightarrow
 \operatorname{Aut}(H_1(M;\Z))=\operatorname{GL}(2,\mathbb F_2)
 \cong\mathfrak S_3 .
\end{equation}
Indeed the three nonzero homology classes are represented by
$i,j,k$, and the quaternionic isometries realize all permutations
of these classes. McCullough's calculation identifies the six
isotopy classes of these isometries with the full mapping class
group, including all components of $\Diff(M)$.

\section{The nonproduct obstruction for a single copy}\label{one}

We first prove the criterion using only degree results for
surfaces in the standard four-sphere. We then compute the input
for the particular surgery manifold in \eqref{mt}.

\subsection{Degree comparisons in the standard sphere}
For a two-knot $L$ use the spin label of the double branched cover.
For a projective plane of normal Euler number $+2$ whose branched
cover has the integral homology of $\overline{\CP}{}^2$, use a
characteristic generator of the second cohomology of the cover.
In both cases $\absdeg$ denotes the absolute mapping degree after
forgetting the group action \cite[Definitions~3.4 and~3.10]{Mi}.
We give the construction for general ambient homotopy spheres in
Section~\ref{degree}.

Two comparisons will be used. First, if the double cover branched
over a two-knot $L'$ is an integral homology four-sphere, then
\begin{equation}\label{connect}
        \absdeg(P_+)=1,\qquad
        \absdeg(P_+\#L')=\absdeg(L')
\end{equation}
by \cite[Proposition~4.33 and Corollary~4.35]{Mi}. The sign of
the Euler number is essential. The standard plane with Euler
number $-2$ has degree zero. Second, by
\cite[Theorem~1.8]{MPT},
\begin{equation}\label{surgcomp}
      X(L')\cong X(L)\ \text{as oriented manifolds}
             \quad\Longrightarrow\quad \absdeg(L')=\absdeg(L)
\end{equation}
for two-knots $L',L$ in $S^4$. The second comparison has no
condition on the induced identification of the two meridians.

\subsection{What a product would imply}
\begin{proof}[Proof of Theorem~\ref{criterion}]
Apply Lemma~\ref{surgery} to $X=X(L)$ and $m$, and form the
marked $W$ of \eqref{Wdef}. The homology hypothesis for the lemma
follows from the exterior calculation in Section~\ref{circle}.
Proposition~\ref{simple} shows that $W$ is an $s$-cobordism.

Suppose $F:W\to M\times I$ is a diffeomorphism. Postcompose with
interval reversal if necessary so that $F$ preserves the ends.
Writing its incoming restriction in the chosen markings as $u$,
postcompose further with $u^{-1}\times\id_I$. The new map fixes
the incoming boundary pointwise in these markings. It preserves
orientation since it takes an inward normal to an inward-pointing
vector there. Denote its outgoing restriction by $v$ and let
$p:M\times I\to M$ be projection. On first homology we have
\[
       v_*=(pF)_*(j_1)_*=(pF)_*(j_0)_*=\id_{H_1(M;\Z)},
\]
where $F$ now denotes the normalized map. By \eqref{mc}, $v$ is
isotopic to the identity. The collar adjustment of
Section~\ref{annulus} and \eqref{caps} give an oriented
diffeomorphism of pairs
\begin{equation}\label{cappedprod}
                 (S^4,P_+)\#(\Sigma,J)\cong (S^4,P_+).
\end{equation}

First forget the surfaces in \eqref{cappedprod}. The ball removed
from the $S^4$ summand is a coordinate ball. It can be shrunk in
its chart and moved to a round ball by ambient isotopy, so its
complement is a standard ball. The parametrized sum therefore
identifies the ambient $S^4\#\Sigma$ with $\Sigma$. Equivalently,
any change of the boundary parametrization of the filling ball
extends over it by \cite[Theorem~3.1]{Mc} for $S^3$. Hence
\eqref{cappedprod} supplies an oriented diffeomorphism
$h:\Sigma\to S^4$.

Now let $J'=h(J)$ and transport the summing chart along $h$.
Taking the connected sum of $\id_{S^4}$ with $h$ shows that the
left side of \eqref{cappedprod} is the pair $(S^4,P_+\#J')$.
In particular, we never require the capped map itself to recover
the knot $J$ from the projective plane.

The cover branched over $J'$ is a homotopy sphere by
Lemma~\ref{surgery}. The cover branched over $P_+\#J'$ is obtained
by summing that cover with $\overline{\CP}{}^2$ at a lift of a
surface point. It has the integral homology required for
diffeomorphism invariance of the projective-plane degree
\cite[Theorem~1.9]{Mi}. Also, by transport of the surgery and
then inverse surgery,
\[
                   X(J')\cong X_\Sigma(J)\cong X(L)
\]
with orientation. We can now use \eqref{cappedprod},
\eqref{connect} and \eqref{surgcomp}, in that order, to obtain
\[
            1=\absdeg(P_+)=\absdeg(P_+\#J')
                  =\absdeg(J')=\absdeg(L).
\]
This contradicts the first hypothesis of Theorem~\ref{criterion}.
\end{proof}

\begin{proposition}\label{single}
For the circle of Proposition~\ref{meridian} in the surgery
manifold of $T=\tau_{2,0}P(-2,3,7)$, the manifold $W$ of
\eqref{Wdef} is not diffeomorphic to $M\times I$.
\end{proposition}
\begin{proof}
For this pretzel knot the twist-roll formula
\cite[Proposition~4.31 and Theorem~4.32]{Mi} gives degree three
in absolute value when the twist number $k$ is even and
$k/2+\alpha$ is odd, where $\alpha$ is the roll number.
Here $(k,\alpha)=(2,0)$, so
\begin{equation}\label{numbers}
                       \absdeg(T)=3 .
\end{equation}
Proposition~\ref{meridian} gives the other hypothesis of
Theorem~\ref{criterion}.
\end{proof}

For the rest of the paper $W$ denotes this particular cobordism,
with the markings fixed in Section~\ref{annulus}. The preceding
argument has decided the product question without having to
determine the diffeomorphism type of $\Sigma$.

\section{Degrees of capped pairs}\label{degree}

To compare two positive iterates there is no preferred identification
of either capped manifold with $S^4$. We give the details of the
degree calculation in this setting. Two different operations on
pairs occur. Summing at a point of the surface multiplies the
degree by a knot degree. Summing away from the surface preserves
the degree.

\subsection{The labels on the cover}

Let $B$ be an oriented smooth homotopy four-sphere and let
$F\subset B$ be a connected surface. Write $D(B,F)$ for the
branched double cover and $\iota$ for its deck transformation.
We consider the following two cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $F$ is a sphere and $D(B,F)$ is an integral homology
four-sphere.
\item $F$ is a projective plane of normal Euler number $+2$,
$D(B,F)$ has the integral homology and form of
$\overline{\CP}{}^2$, and $\iota^*=-1$ on $H^2(D(B,F);\Z)$.
\end{enumerate}
In both cases $H^1(B;\Z/2)=0$ and $[F]=0$ in $H_2(B;\Z/2)$.
Thus the general construction for nice pairs in
\cite[Definition~3.1, Lemma~3.2 and Definition~3.3]{Mi} applies.
In particular, the cover is unique, and Real $\Spin^c$ structures
are indexed by anti-invariant integral characteristic classes $c$
on the cover. A Real structure here is an antilinear involution
of the spinor bundle compatible with Clifford multiplication
and covering $\iota$.

Write $D=D(B,F)$. The real virtual dimension for a label $c$ is
\[
            \frac{c^2-\sigma(D)}8-b^+_{-\iota^*}(D),
\]
where the second term is the positive index on the anti-invariant
subspace. The first term is the complex index of the ordinary
Dirac operator. It is also the real index of the restriction to
fixed spinors, since the kernel and cokernel are complexifications
of their Real parts. The form contribution is $-b^+_{-\iota^*}$
because the anti-invariant parts in degrees zero and one vanish.

In case (i) there is only the label $0$ and its virtual dimension
is zero. In case (ii) choose a generator $e$ with $e^2=-1$.
The characteristic elements are $(2a+1)e$ for $a\in\Z$. Since
$\sigma(D)=-1$ and the positive subspace vanishes, their dimensions
are
\[
                    \frac{1-(2a+1)^2}{8}=-\frac{a(a+1)}2 .
\]
Thus precisely the two labels $e,-e$ have dimension zero.
For each such label the underlying nonequivariant Real
Bauer--Furuta map is a stable map of spheres of equal dimension.
Define
\begin{equation}\label{degree-def}
 \absdeg(B,F)=\max_c\bigl|\deg\Psi(B,F,c)\bigr|
\end{equation}
over the indicated labels. Taking both signs avoids choosing a
generator. The deck transformation exchanges the two labels
and is itself equivariant, so naturality gives equal absolute
degrees. Thus in $S^4$ this agrees with
\cite[Definitions~3.4 and~3.10]{Mi}.
For the standard positive projective plane the cover is
$\overline{\CP}{}^2$ with complex conjugation, and both labels have
absolute degree one \cite[Proposition~4.33]{Mi}.

An orientation-preserving diffeomorphism of pairs preserves
\eqref{degree-def}. In tubular charts it may first be straightened
to its normal bundle map and made fiberwise orthogonal by polar
decomposition. The exterior lift exists by uniqueness of the meridional
double cover. In the normal squaring model an orthogonal map
is locally of the form $z\mapsto \lambda z$ or
$z\mapsto \lambda\bar z$, with $|\lambda|=1$. Its lift has the
same form with $\lambda$ replaced by a local square root. The
exterior lift determines the choice of sign on each chart, so
these local extensions agree. Naturality now permutes the
specified labels and preserves the absolute degrees.

\subsection{The degree of the belt sphere}

\begin{lemma}\label{belt}
For the pair constructed in Section~\ref{circle},
$\absdeg(\Sigma,J)=3$.
\end{lemma}
\begin{proof}
Use the comparison with surgery in \cite[Section~7, in particular
the paragraph preceding Proposition~7.3 and its proof]{MPT}.
The authors state Proposition~7.3 for the standard sphere and
explicitly observe that the proof applies to a two-knot in a
homology four-sphere. Here are the identifications for this use.

The sphere label is zero by Lemma~\ref{surgery}. On the common
exterior the branched cover and the connected double cover of $X$
are the same meridional double cover. Indeed $m$ generates
$H_1(X;\Z)$ up to sign. The double cover of the mapping torus
is obtained by running twice around the base. Since $\phi^2=\id$,
we have
\[
   \widetilde X=S^1\times Y,\qquad
   \widetilde\iota(z,y)=(-z,\phi(y)).
\]
In particular all its first cohomology is invariant and its second
cohomology vanishes. The preimage of the new surgery circle
is connected because $\ell(m)$ is odd. Write $E$ for the exterior
of this lift. Removing a circle in codimension three induces an
isomorphism on $\pi_1$, so $H^1(E;\R)$ is also invariant.
The two ways of closing $E$ are
\[
 \begin{aligned}
       D(\Sigma,J)&=E\cup_{S^1\times S^2}(D^2\times S^2),\\
       \widetilde X&=E\cup_{S^1\times S^2}(S^1\times D^3).
 \end{aligned}
\]
Both decompositions use the framing of the same surgery circle.

The comparison cuts along $S^1\times S^2$ with the free
half-translation on $S^1$. The two fillings upstairs are
$D^2\times S^2$ with rotation of the disk through $\pi$, and
$S^1\times D^3$ with half-translation of the circle. The boundary
has a unique Real label and Real Floer spectrum $S^0$
\cite[Lemma~4.7]{BM}. Keep the Real structure induced on the
exterior by the branched cover. Uniqueness of the boundary
structure lets us glue it to the standard free filling, and
\cite[Lemma~7.1]{MPT} identifies the resulting closed structure.
The half-translation acts trivially on $H^1$ of the boundary
and of $S^1\times D^3$. Thus none of the terms in this gluing
has anti-invariant first cohomology. Both filling maps have
absolute degree one, as in \cite[Proposition~7.3]{MPT}. Pairing
the same relative class of $E$ with the two units gives the same
absolute degree.

Denote the absolute degree on the connected double cover of the
oriented surgery manifold by $|\deg(X)|$, as in \cite[Section~7]{MPT}.
The comparison for $J$ just made, followed by the standard-sphere
comparison for $T$, gives
\[
               \absdeg(\Sigma,J)=|\deg(X)|=\absdeg(T)=3 .
\]
Here the middle equality uses $X=X(T)$, and the last uses
\eqref{numbers}. No identification of $\Sigma$ with $S^4$ has
entered the calculation.
\end{proof}

\subsection{Summing on the branch surface}

\begin{lemma}\label{mult}
Suppose $(B,F)$ is of type \textup{(ii)} and $(B',L)$ of type
\textup{(i)}. Then their connected sum at surface points is of
type \textup{(ii)} and
\[
 \absdeg(B\#B',F\#L)=\absdeg(B,F)\absdeg(B',L).
\]
\end{lemma}
\begin{proof}
In a disk chart with coordinates $(u,z)\in\R^2\times\mathbb C$
the cover is $(u,z)\mapsto(u,z^2)$. The gluing reflection in the
tangent disk lifts to the same reflection in $u$, leaving $z$
unchanged. Thus upstairs we perform an equivariant connected sum
at fixed points. In particular the underlying cover is
$D(B,F)\#D(B',L)$. Its second cohomology, pairing and deck action
come from the first summand. The Euler number of the normal
bundle is unchanged because $\nu L$ has a global framing.
The two labels restrict to $(e,0)$ and $(-e,0)$.

Apply the relative Real gluing formula
\cite[Theorem~2.12 and Corollary~2.14]{Mi} as in the proof of
Proposition~3.6 and the statement of Theorem~3.11 there. The cutting sphere carries
the half-turn with fixed circle, the double cover branched over
the unknot. All pieces, the seam and their quotients are connected.
The first real cohomology of the pieces, seam and closed cover
vanishes. The matching boundary label is the restriction of the
closed one. These are the hypotheses for the connected-boundary
pairing.

After forgetting the residual group action the normalized Floer
spectrum of this seam is $S^0$. For the round metric, positive
scalar curvature leaves only the reducible. The linearization on
the Coulomb slice has no kernel. Desuspending its negative space
leaves the sphere, with zero index correction. This is the sphere calculation in the
connected-sum argument of \cite[Section~3]{Mi}. The duality map
therefore pairs the two relative classes by multiplication up to
sign. The two standard ball pieces have unit absolute degree
because gluing them gives the standard unknotted sphere, of degree one
\cite[Theorem~1.8]{Mi}. Filling either punctured summand by such
a ball recovers its closed degree. Multiplication for each label,
followed by the maximum in \eqref{degree-def}, proves the formula.
\end{proof}

\subsection{Summing off the branch surface}

We first record the ordinary calculation needed when the boundary
components upstairs are exchanged.

\begin{lemma}\label{ball}
Let $\Theta$ be an oriented smooth homotopy four-sphere and
$A=\Theta\setminus\Int D^4$ for a coordinate ball. The underlying
map of the ordinary $S^1$-equivariant relative Bauer--Furuta
invariant of $A$ has absolute degree one.
\end{lemma}
\begin{proof}
Use the unique spin structure and a product collar with round
boundary. We have $b_1(A)=b^+(A)=\sigma(A)=0$. We explain the two
steps from the fixed-point calculation to the ordinary degree.

\emph{Suspensions and fixed points.}
Use the finite approximation of \cite[Section~3.6, equations
(37)--(40)]{Man}, restricted from $\mathrm{Pin}(2)$ to $S^1$.
Before restriction the map has the form
\[
             S^{U'}\longrightarrow S^U\wedge I_\tau^\nu .
\]
Here $I_\tau^\nu$ is the boundary Conley index. On the round
three-sphere it is the sphere of the negative spectral space
$V_\tau^0$ in the cut-off interval, and the boundary correction
$n$ is zero \cite[Section~3.8]{Man}. Positive scalar curvature
is used only on the boundary. Write
$V_\tau^0=\widetilde{\R}^{\,s}\oplus\mathbb H^q$, where
$\widetilde{\R}$ denotes the real sign representation of
$\mathrm{Pin}(2)/S^1$ pulled back to $\mathrm{Pin}(2)$.
If the two multiplicities in $U',U$ are $(m',p')$ and $(m,p)$,
respectively, the index formulas are
\[
       m'-m=s-b^+(A)=s,\qquad
       p'-p=q+\frac{n}{2}-\frac{\sigma(A)}{16}=q .
\]
Consequently $U'\cong U\oplus V_\tau^0$. After a choice of this
identification we have an $S^1$-map $u:S^V\to S^V$ for a single
representation $V$. The map on circle fixed points is the
compactification of an injective linear operator with cokernel
of dimension $b^+(A)$ by \cite[equation (40)]{Man}. Thus
$\deg u^{S^1}=\pm1$.

\emph{Forgetting the action.}
Write $V=V^{S^1}\oplus V_{\rm mov}$. Pullback
by $u$ on the reduced integral Borel Thom class is multiplication
by its ordinary degree, as seen by restriction to a fiber.
Restriction of the same class to the fixed sphere is its Thom
class times the equivariant Euler class of $V_{\rm mov}$. Thus
\[
  \bigl(\deg u-\deg u^{S^1}\bigr)e_{S^1}(V_{\rm mov})=0
                  \quad\text{in }\Z[z]=H^*(BS^1;\Z).
\]
Indeed, writing the moving part as a sum of complex lines
of nonzero weights $w_1,\ldots,w_b$, its Euler class is
$\pm(w_1\cdots w_b)z^b$. This is a nonzero element of the
integral domain $\Z[z]$, also when $b=0$. Cancelling gives
$\deg u=\deg u^{S^1}$ for compatible orientations.
\end{proof}

\begin{proposition}\label{off}
If $(B,F)$ is of type \textup{(ii)} and a homotopy four-sphere
$\Theta$ is summed into a ball disjoint from $F$, then
\[
                    \absdeg(B\#\Theta,F)=\absdeg(B,F).
\]
\end{proposition}
\begin{proof}
Remove the two balls upstairs over the summing ball, leaving a
connected manifold $R$ with two exchanged boundary components.
The cover after summing is obtained by attaching two copies of
$A=\Theta\setminus\Int D^4$ to $R$, exchanged by the involution.
Both copies carry the orientation induced by $\Theta$.

We compare two fillings of the \emph{same} equivariant manifold
$R$. For $C=D^4$ or $C=A$ write
\[
             D_C=R\cup_{S^3\sqcup S^3}(C\sqcup C).
\]
By Mayer--Vietoris the maps $H^2(D_C;\Z)\to H^2(R;\Z)$ are
isomorphisms respecting the form and involution. In particular
the new pair is of type (ii). Fix either closed label for
$D_{D^4}$ and restrict its Real structure to $R$. The boundary
spin$^c$ structure on either sphere is unique. The extension in
\cite[Corollary~2.15]{Mi} uses the spin structure on one copy
of $C$ and the conjugate structure on the other. For $C=A$
this gives precisely the corresponding label on $D_A$.

For the gluing theorem \cite[Theorem~2.12]{Mi} take $X_0=R$,
$X_1=C\sqcup C$ and seam $Y_0=S^3\sqcup S^3$. All first
cohomology groups vanish. The closed cover and $R$ are connected,
so their anti-invariant $H^0$ groups vanish. Both $X_1$ and $Y_0$
have connected quotient. Their anti-invariant $H^0$ groups are
nonzero, but restriction between them is the isomorphism
\[
  H^0(X_1;\Z)^-\longrightarrow H^0(Y_0;\Z)^-,\qquad
                   (a,-a)\longmapsto (a,-a).
\]
Thus the disconnected seam contributes no extra degree-one
cohomology. The boundary orientations are induced from $R$ and
the two fillings are attached by orientation-reversing maps.
Opposite sphere parametrizations give the notation $-Y\sqcup Y$
in \cite[Corollary~2.15]{Mi}.

A Real configuration on the exchanged components is determined
by an ordinary configuration on just one copy of $C$. The
configuration on the second copy is its conjugate. Accordingly,
the exchanged-component formula \cite[Corollary~2.15, equation
(4)]{Mi} pairs the fixed relative class of $R$ with
\[
                  \operatorname{Res}^{S^1}_{\{\pm1\}}\Psi(C),
\]
a single copy of the ordinary relative class with the action
restricted. After forgetting the remaining action, the two
possible filling classes are units in $\pi_0^S\cong\Z$ by
Lemma~\ref{ball}, applied also to the complement of a ball in
$S^4$. They differ by at most a sign under the same boundary
identification. Pairing with the class of $R$ therefore gives
equal absolute degrees for each label, which proves the claim.
\end{proof}

\section{Iteration and boundary markings}\label{powers}

\begin{lemma}\label{powerdeg}
For each $n\geq 0$ and each oriented smooth homotopy four-sphere
$\Theta$, the marked cobordism $W^n\#\Theta$ has equal end maps
on integral first homology. Its capped pair is of type
\textup{(ii)} and satisfies
\begin{equation}\label{growth}
                \absdeg\bigl(\mathcal C(W^n\#\Theta)\bigr)=3^n .
\end{equation}
\end{lemma}
\begin{proof}
For a marked self-$h$-cobordism $V$ with inclusions $j_0,j_1$ let
\[
      T_V=(j_1)_*^{-1}(j_0)_*\in\operatorname{Aut}H_1(M;\Z).
\]
Gluing $V'$ after $V$ identifies the outgoing map of $V$ with
the incoming map of $V'$ in the union. Thus the transport in
the union is $T_{V'}T_V$. The boundary inclusions remain homotopy
equivalences since the gluing maps into the pieces are cofibrations
and homotopy equivalences. By Proposition~\ref{simple}, $T_W=\id$,
so $T_{W^n}=\id$.

A punctured homotopy sphere is simply connected and acyclic,
hence contractible. The boundary identification to the sphere of
the removed ball extends to a map of the punctured homotopy sphere
to the ball, by contracting radially on a collar and mapping the
rest to the center. This map is a homotopy equivalence. Gluing to
the identity on the ball exterior gives a homotopy equivalence
$W^n\#\Theta\to W^n$ fixed on both ends. The equality of the end
maps follows, and all torsions vanish since $\Wh(Q_8)=0$.

Consider the innermost disk bundle in $\mathcal C(W^n)$. Inserting
one more copy of $W$ before this cap replaces the disk bundle by
$W\cup N_i$. The outer marking identifies the new outer disk
bundle with the old inner one by radial rescaling. The inner
marking extends over the new cap by the bundle map in
Section~\ref{annulus}. Consequently, as oriented pairs,
\[
              \mathcal C(W^{n+1})\cong
                    \mathcal C(W^n)\#(\Sigma,J),
\]
where the sum is at a point of the zero section. This description
uses the chart in the rescaled disk bundle at each step. No
interchange of summing disks on a nonorientable surface is needed.
Starting with \eqref{caps}, Lemmas~\ref{belt} and~\ref{mult}
give the stated type and degree by induction. A ball in the interior
of the cobordism misses the zero section of the cap, so
Proposition~\ref{off} gives \eqref{growth}.
\end{proof}

\subsection{Forgetting the markings}
By \eqref{growth}, a diffeomorphism preserving both markings up
to isotopy must preserve the exponent. An arbitrary boundary map
can permute the three nonzero classes of $H_1(M;\Z)$ and in
particular can move the class of the normal circle. There is then
no reason for it to extend over the prescribed disk bundle.
We show how to eliminate the boundary maps before capping.

\begin{lemma}\label{repeat}
Suppose a diffeomorphism
\[
        f:W^a\# A\longrightarrow W^b\# B
\]
exists, where $a,b\geq 0$ and $A,B$ are smooth homotopy
four-spheres. The two boundary restrictions in the markings
have the same class $h$ in $\pi_0\Diff(M)$. Record the permutation
of the ends by $\epsilon\in C_2$. Write
$a\xrightarrow{g} b$ for the existence of such a diffeomorphism
with $g=(\epsilon,h)$, allowing the two spheres to vary. Then
\begin{align*}
 a\xrightarrow{g} b&\ \Longrightarrow\
                   ka\xrightarrow{g}kb\quad(k\geq 1),\\
 a\xrightarrow{g} b,\quad b\xrightarrow{g'}c&\ \Longrightarrow\
                   a\xrightarrow{g'g}c .
\end{align*}
\end{lemma}
\begin{proof}
Let $i_0,i_1$ and $j_0,j_1$ be the marked inclusions in the
source and target, respectively. Write $f_\alpha$ for the map
of $M$ determined by the restriction to end $\alpha$. Thus on
first homology
\[
        (f_\alpha)_*=(j_{\epsilon(\alpha)})_*^{-1}f_*(i_\alpha)_*,
                       \qquad \alpha=0,1 .
\]
Lemma~\ref{powerdeg} makes this expression independent of $\alpha$.
By \eqref{mc} the two restrictions represent a common mapping
class $h$. By isotopy on collars we may take
both restrictions to be the same representative of $h$ and use
product maps near the ends.

For the first implication, glue $k$ copies of $f$, in reverse
order on the target if the ends are interchanged. Adjacent maps
agree along every seam. The $k$ summing balls on each side can
be joined in order by disjoint interior arcs forming a tree. A
regular neighborhood of the balls and arcs is a ball, and the
replacement inside it is a punctured connected sum of $k$ homotopy
spheres. This holds also for a stack of cylinders. At each of the
two free ends the boundary restriction is still a single copy of
the chosen representative of $h$. This accounts for the unchanged
label $g$ in the first implication.

For the second implication, write the two middle manifolds as
$W^b\#B$ and $W^b\#C$. Take two disjoint summing balls in
$\Int W^b$. We may realize both middle manifolds using these
balls, since oriented ball charts can be moved by interior
isotopies. Sum the target of the first map with $C$ and the
source of the second with $B$, using the respective unused balls.
The middle manifolds are now both $W^b\#B\#C$, with the same
markings. Transport the extra sum through each map using the
preimage or image chart, reversing the orientation of the
extra sphere on the far side if the map reverses orientation.
For example, if both maps preserve orientation and the last
target is $W^c\#D$, the extended maps have the form
\[
     W^a\# A\# C\longrightarrow W^b\# B\# C
             \longrightarrow W^c\# D\# B .
\]
They compose with boundary data $g'g$ since the same mapping
class occurs at both ends of each map. The orientation changes
described above affect only the added spheres. No cancellation
law for connected sums of homotopy spheres is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose $n\xrightarrow{g}m$. If $m=0$, the product map on the
target cylinder given by a representative of $h^{-1}$ on every
slice, combined with interval reversal when necessary, cancels
the boundary data. Carry the summing ball along by this map,
allowing the orientation of the target sphere to change. We have
$n\xrightarrow{1}0$, whence $3^n=1$ by capping and
\eqref{growth}. The case $n=0$ follows by inversion of the
diffeomorphism.

Now assume $n,m>0$. Let $t$ be the order of $g$ in
$C_2\times\pi_0\Diff(M)$, which is finite by \eqref{mc}.
The two operations in Lemma~\ref{repeat} have different effects.
For instance, when $t=2$ we stack $n$ copies of the comparison
and then $m$ copies to obtain
\[
              n^2\xrightarrow{g}nm\xrightarrow{g}m^2.
\]
The composite has trivial boundary data, even if the original
map interchanges the ends. In general, for $0\leq i<t$, repeat
the given comparison
$n^{t-1-i}m^i$ times. Lemma~\ref{repeat} gives
\[
        n^{t-i}m^i\xrightarrow{g} n^{t-i-1}m^{i+1}.
\]
Composing these $t$ comparisons gives
$n^t\xrightarrow{g^t}m^t$. The ends are now preserved and both
boundary maps are isotopic to the identity. Capping and applying
\eqref{growth} give $3^{n^t}=3^{m^t}$, so $n=m$.
\end{proof}

\subsection{Other odd degrees}

\begin{corollary}\label{odd}
For every odd integer $d\geq 3$ there is a choice $W_d$ of the
cobordism in Theorem~\ref{main} for which
$\absdeg(\mathcal C(W_d^n\#\Theta))=d^n$ for all $n\geq 0$.
\end{corollary}
\begin{proof}
Put $r=3d-2$ and take the Montesinos knot associated to the
negative definite plumbing of $\Sigma(2,3,r)$, as in
\cite[Example~4.14]{KPT}. Here $r\geq7$ and $(r,6)=1$.
The surgery manifold of its two-twist spin is the mapping torus
of the Montesinos involution. A section through a fixed point
meets a fiber once, so the fiber represents a primitive class.
The connected double cover with its deck action is again
$(S^1\times Y,(z,y)\mapsto(-z,\phi(y)))$, now with
$Y=\Sigma(2,3,r)$ in the plumbing convention. Reversing the
orientation of the fiber changes the orientation of the mapping
torus. The map $(z,y)\mapsto(\bar z,y)$ commutes with the deck
action and reverses the circle orientation, giving an oriented
identification between the two conventions.

For this cover \cite[Example~5.5]{Ku} computes the absolute
degree as $|1+4\chi_-|$, where $\chi_-$ is the Euler characteristic
of the anti-invariant part of reduced monopole Floer homology over
$\R$. In the case $r=12k+1$ the involution permutes $k$ pairs of
basis elements in even grading. The $k$ differences span the
anti-invariant summand, giving $\chi_-=k$. For $r=12k-5$ the
same permutation representation occurs in odd grading modulo
the invariant diagonal line. Taking the quotient leaves all
$k$ anti-invariant differences, so $\chi_-=-k$. Consequently
the degree is
\[
 \begin{cases}
 4k-1 &\text{if }r=12k-5,\\
 4k+1 &\text{if }r=12k+1 .
 \end{cases}
\]
These cases correspond respectively to $d=4k-1$ and $d=4k+1$.

The group in \eqref{central} now has triangle quotient
$\Delta(2,3,r)$. The homology sphere group is still perfect and
the reflection still fixes all cone points. The proof of
Proposition~\ref{meridian} changes only in the last relation of
the cyclic quotient, where $y^3=y^r=1$ again forces $y=1$.
Thus the new belt sphere satisfies Lemma~\ref{surgery}, and the
comparison of Lemma~\ref{belt} gives it degree $d$. The annulus
construction and the proof of Theorem~\ref{main} now apply with
$d$ in place of $3$.
\end{proof}

For instance $r=7$ and $r=13$ give marked cobordisms of degrees
$3$ and $5$, respectively. For a fixed $d$, Lemma~\ref{repeat}
compares powers of the same cobordism. A comparison between
different choices of $d$ by capping still requires the markings.

\renewcommand{\bibliofont}{\normalfont\small}

\end{document}